\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\newcommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\opening}[2]{\hypersetup{pdftitle={#1},pdfsubject={#2}}
\begin{center}\vspace*{-1mm}{\LARGE\bfseries #1\par}\vspace{3mm}
{\large Eren Ercan}\quad\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}\end{center}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\begin{document}
\newcommand{\Aug}{\Delta}
\newcommand{\clG}{\overline G}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Fix}{\operatorname{Fix}}
\opening{Prime ideals and the unique just infinite quotient of a branch group algebra}{The prime spectrum and Jacobson radicals in characteristic two}
\begin{abstract}
For every finitely generated branch torsion $p$-group in characteristic $p$, the tree algebra is the unique just infinite quotient of the group algebra. Its kernel is independent of the branch action. Over every field of characteristic two the prime ideals of the first Grigorchuk group algebra correspond to closed subsets of the boundary up to the closure of the group. The ideal is the kernel of the action on translates of the labelled set. Every prime is an intersection of primitive ideals from finite sets, so the prime radical equals the Jacobson radical in every quotient. A closed set with dense isolated points gives a primitive ideal. In particular there are continuum many primitive ideals over the prime field. The same classification holds for torsion generalised multi-edge spinal groups with at most one generator on each directing ray, and for rank-two families satisfying a test on pairs of columns, allowing zero columns. The prime spectrum and the radical formula are preserved by every extension of the coefficient field. The main step shows that the discrepancies between pointwise and neighbourhood agreement generate nilpotent ideals for each finite list of operators.
\end{abstract}
\tableofcontents

\section{The classification}
Let $G$ be the first Grigorchuk group acting on the binary rooted tree, $X$ its boundary, $\clG$ its closure for agreement on finite levels and $K$ any field of characteristic two. For a closed $F\subseteq X$ let
\[
        P_F=\ker\big(K[G]\longrightarrow
             \operatorname{End}_K K^{(G\cdot\iota_F)}\big),
       \qquad \iota_F:F\hookrightarrow X .
\]
Here $G$ acts by composition on the left. Points retain their labels. Thus a finite sum $f=\sum a_g g$ belongs to $P_F$ precisely when on each translate $bF$ the coefficients sum to zero in every class of terms agreeing pointwise there. This test is unchanged if $b$ ranges over $\clG$. Indeed a failure can be witnessed on a finite set of points, separating their images already at a finite level. In particular $P_\varnothing$ is the augmentation ideal, a singleton gives the tree representation, and $P_X=0$.

Give the space $\mathcal H$ of closed subsets, including the empty set, the topology of agreement of the sets $F_n$ of occupied vertices at each finite level $n$. This space is compact by the inverse limit description. A family is hereditary if it contains every closed subset of each of its members. Write $E\preceq F$ if $E\subseteq bF$ for some $b\in\clG$.

\begin{theorem}\label{classification}
For $A=K[G]$ the mutually inverse order-reversing maps
\[
 \mathcal D\longmapsto \bigcap_{F\in\mathcal D}P_F,\qquad
 I\longmapsto\{F:I\subseteq P_F\}
\]
identify the closed invariant hereditary families in $\mathcal H$ with the semiprime ideals $I$ of $A$. These are exactly the ideals for which $\Jac(A/I)=0$. The empty intersection is $A$. In particular
\begin{enumerate}
\item for every two-sided ideal $I$, the preimage of both the prime radical and $\Jac(A/I)$ is the intersection of all $P_E$ containing $I$, even restricting to finite $E$;
\item the prime ideals are precisely the $P_F$, with
\[
            P_F\subseteq P_E\quad\Longleftrightarrow\quad E\preceq F .
\]
Equality means that $E$ and $F$ lie in the same $\clG$-orbit;
\item if the isolated points of $F$ are dense in $F$, then $P_F$ is primitive. There are $2^{\aleph_0}$ distinct primitive ideals.
\end{enumerate}
\end{theorem}

The tree enveloping algebra is the quotient for a single ray. Its primitivity is due to Bartholdi \cite{B,Err}, with scalar descent as in \cite{Spinal}. The full algebra has zero radical by \cite[Theorem 1]{Spinal}. Theorem~\ref{classification} determines which further quotients have zero radical. All its conclusions also hold for the odd-prime groups of Corollaries~\ref{odd} and~\ref{paired}, including every torsion GGS group with a nonzero defining vector. It leaves open whether $P_X$ itself is primitive.

\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.35\linewidth}YL{.17\linewidth}@{}}
\rowhead
Branch torsion $p$-group & A closed set for each prime ideal & \link{between}{Thm.}\\
Sublinear inverted orbits and finite germs & Annihilators of simple modules & \link{germ}{Thm.}\\
Nonlocal tree algebra & Primitivity for dense isolated points & \link{dense}{Thm.}\\
First Grigorchuk group & Nilpotent ideals modulo $L_F$ & \link{primegerm}{Thm.}\\
Branch torsion $p$-group & Largest ideal of infinite codimension & \link{unique}{Thm.}\\
Spinal groups & Separation with zero columns & \link{paired}{Cor.}\\
First Grigorchuk group & The semiprime ideals & Section~\ref{end}\\
\bottomrule\end{tabularx}}

\section{Recovering a closed set from a prime ideal}
We now allow a finitely generated branch torsion $p$-group $G$ on a locally finite rooted tree with at least two children per vertex, in characteristic $p$. This means that $G$ is transitive on each level and that
\[
             N_n=\prod_{|v|=n}R_v
\]
has finite index. Here $R_v$ is the rigid stabilizer, consisting of elements supported in the cylinder $[v]$ of rays through $v$. The product is internal and normal. Write $\Aug D$ for the augmentation ideal of $K[D]$. Each $R_v$ is finitely generated, and $R_v'$ has finite index in $R_v$ since the abelianization is finitely generated and torsion.

We use a second ideal $L_F$. On each translate $bF$, $b\in\clG$, group terms which agree on an open neighbourhood of $bF$. Require zero sum in every such class. These conditions define a two-sided ideal by translation and composition. Clearly $L_F\subseteq P_F$.

\begin{theorem}\label{between}
For every prime ideal $Q$ of $K[G]$ there is a unique $\clG$-orbit of closed sets $F$ such that
\[
                          L_F\subseteq Q\subseteq P_F .
\]
\end{theorem}
\begin{proof}
For a set $S$ of vertices on level $n$ write $D_S$ for the pointwise fixer of the union of its cylinders and $H_S$ for its setwise stabilizer. Put
\[
                  A_S=\prod_{v\in S}\Aug R_v,\qquad A_\varnothing=K1 .
\]
Choose $S$ maximal with $A_S\not\subseteq Q$. All maximal choices are conjugate. Indeed for two choices $S,T$ primeness gives $A_S g A_T\not\subseteq Q$ for some $g\in G$. But $A_S\,{}^g A_T\subseteq A_{S\cup gT}$, whence $S=gT$.

For this maximal $S$ every positive power of $A_S$ survives modulo $Q$. More generally suppose a subspace $B$ is invariant under conjugation by $H_S$, is contained in $A_S K[H_S]$ and survives. Products $B g B$ vanish modulo $Q$ for $g\notin H_S$, by maximality. If $B^j$ survives then $B^j K[G] B$ survives by primeness, so $B^{j+1}$ survives by moving the intervening elements of $H_S$ to the right. This proves the assertion by induction.

Now $D_S\cap N_n$ is the product of the remaining rigid factors. Thus $A_S\Aug(D_S\cap N_n)\subseteq Q$. Since $D_S/(D_S\cap N_n)$ is a finite $p$-group, some power of $\Aug D_S$ is in the ideal generated by $\Aug(D_S\cap N_n)$ in $K[D_S]$. As $D_S$ commutes with the selected factors, $B=A_S\Aug D_S$ has a power in $Q$. The preceding paragraph gives
\begin{equation}\label{inactive}
                         A_S\Aug D_S\subseteq Q .
\end{equation}

The maximal patterns are compatible on successive levels. A surviving product projects to a surviving product on the parents by subgroup inclusion. Conversely the product of the child groups at $v$ is normal of finite index in $R_v$. A high power of $\Aug R_v$ lies in the sum of the right ideals generated in $K[R_v]$ by the child augmentation ideals, by nilpotence for the finite $p$-quotient. Expand a surviving high power of $A_S$ using these inclusions. Some selection of one child per member of $S$ must survive. Extending it to a maximal pattern and using conjugacy proves compatibility. Nested choices define a closed set $F$, unique up to $\clG$ by compactness.

For $f\in L_F$ a common level suffices for cancellation on all the occupied cylinders, grouped by agreement on their union. Indeed for each translate take a level whose occupied cylinders are inside the finitely many required neighbourhoods. The same cancellations persist for every translate having the same pattern and on refinement. Take a finite subcover. By \eqref{inactive} we have $f A_{S'}\subseteq Q$ for every translate $S'$ of the pattern at that level. Thus $f K[G] A_S\subseteq Q$, proving $f\in Q$.

\paragraph{Separating terms.}
Suppose $f\notin P_F$. On a nonempty open set of $b\in\clG$ the failure persists, because the classes can only split after the different restrictions have been separated. Shrink this open set so for each pair of terms $g,h$ both tests
\[
              g|_{bF}=h|_{bF},\qquad gbF=hbF
\]
are constant. Each test is closed, so one can successively pass to its interior or its open complement. Choose $b$ there and put $Y=bF$. Multiply on the left by the inverse of a term in a class with nonzero sum and normalize that sum to one.

Each term in the identity class fixes a neighbourhood of $Y$ pointwise. Indeed it fixes $tY$ for all $t$ in a sufficiently small open subgroup of $\clG$. Every such subgroup has open orbits on $X$, since it has finite index in a compact transitive group. At a sufficiently deep level $n$, these terms consequently lie in $D_{Y_n}$, and every term moving $Y$ setwise moves $Y_n$ as a set.

For a term $g$ preserving $Y$ as a set but outside the identity class, choose $\xi\in Y$ moved by $g$. The set $Y$ contains an open neighbourhood of $\xi$. To see this choose a cylinder $U$ at $\xi$ disjoint from $gU$ and so small that $g(tY)=tY$ for every $t\in R_U$. Since $gY=Y$ and $t$ fixes $gU$, it follows that $tY\cap U=Y\cap U$. The closure of the $R_U$-orbit of $\xi$ is open, since it is the orbit under the closure of the finite-index level product. This proves the assertion.

Thus for the remaining terms $g_1,\ldots,g_l$ choose cylinders $U_i$ in $Y$ with all $U_i,g_iU_i$ mutually disjoint. Choose the rays first, avoiding finitely many rays and preimages, then shrink. Take all the $U_i$ at a common level $m\ge n$ and put $S=Y_m$. By maximality $A_S g A_S\subseteq Q$ for terms moving $Y_m$ setwise. By \eqref{inactive} terms in the identity class can be replaced by the identity between these two spaces. If $f\in Q$, then
\[
            A_S\Big(1+\sum_{i=1}^l a_i g_i\Big) A_S\subseteq Q .
\]
The space of middle factors with this property is stable under multiplication on either side by $H_S$. Apply to the middle factor the commuting operations
\[
             T\longmapsto T h_i-(g_i h_i g_i^{-1})T,\qquad h_i\in R_{U_i},
\]
where $R_{U_i}$ denotes the rigid group of the indicated cylinder. The $i$th kills $g_i$. The result is $\prod_i(h_i-g_i h_i g_i^{-1})$. Conjugate by $k_i\in R_{U_i}$ and subtract for each $i$, then multiply by the inverses of the $h_i$. The displaced copies commute with every $k_i$. As in \cite[Theorem 5]{Spinal}, the resulting commutator differences and multiplication in each commuting slot give
\[
                       A_S\Big(\prod_i\Aug R_{U_i}'\Big) A_S\subseteq Q .
\]
For each selected slot a high power of its augmentation ideal lies in $(\Aug R_{U_i}') K[R_{U_i}]$, by finiteness of the abelianization. Other slots lie in $K[H_S]$ and commute with these. Thus a power of $A_S$ lies in $Q$, a contradiction which also covers $l=0$. This proves the upper inclusion.

Finally a product $\prod_{v\in T}(g_v-1)$ with $g_v\in R_v$ at one level lies in $L_F$ for all choices if no translate of $F_n$ contains $T$. If some translate contains $T$, choose each $g_v$ moving one of its rays in that cylinder. Such a move exists by the open orbit closure argument. The $2^{|T|}$ restrictions are distinct, so this product is outside $P_F$. These tests recover all subsets of translates of $F_n$, hence the orbit by taking maximal subsets and then passing to the limit.
\end{proof}

\section{From neighbourhoods to points}
Call a ray singular for $g$ if $g$ fixes the ray and fixes no neighbourhood of it pointwise. The germ group at a ray is its stabilizer modulo the subgroup fixing some neighbourhood pointwise.

\begin{theorem}\label{germ}
Suppose each element has finitely many singular rays, the germ groups there are finite, and at every such ray $\xi$ the inverted orbit bound
\[
  \max_{s_i\in S}\big|\{\xi,s_1^{-1}\xi,s_1^{-1}s_2^{-1}\xi,\ldots,
                             s_1^{-1}\cdots s_n^{-1}\xi\}\big|=o(n)
\]
holds for a finite symmetric generating set $S$. Then $P_F/L_F$ is locally nilpotent for every closed $F$. For a primitive ideal $Q$ in Theorem~\ref{between} this implies $Q=P_F$.
\end{theorem}
\begin{proof}
Fix finitely many elements of $P_F$ and write a product of $n$ of them, acting from right to left. At a current translate $Y$ split the next factor into classes agreeing on $Y$. A class with representative $r$ contributes $r u$, where $u$ is a linear combination of elements fixing $Y$ pointwise, with coefficient sum zero. All such elements are quotients of terms from a fixed finite list. Their singular rays belong to a fixed finite set $T$.

Start at any $Y_0=bF$ and make these choices successively. On a resulting branch put $p_j=r_j\cdots r_1$, $p_0=1$. Since the terms of $u_j$ fix $p_{j-1}Y_0$ pointwise, the contribution is
\[
          p_n (p_{n-1}^{-1}u_n p_{n-1})\cdots(p_0^{-1}u_1 p_0).
\]
Each parenthesis is in the augmentation ideal of the pointwise fixer of $Y_0$. Modulo agreement on neighbourhoods its terms have nontrivial germs only on
\[
                         Y_0\cap\bigcup_{j=0}^{n-1}p_j^{-1}T .
\]
The size is $o(n)$ uniformly, by spelling the representatives with bounded length. The pointwise fixer modulo neighbourhood agreement embeds in the product of the germ groups at the points of $Y_0$, since the neighbourhoods of individual points can be united. The terms on this branch therefore lie, after passage to germs, in a product of $o(n)$ finite $p$-groups of bounded order. Conjugation identifies their germs with germs at members of $T$.

The augmentation ideal in a direct product group algebra of $k$ such groups has nilpotence index at most $1+k(M-1)$ if the orders are bounded by $M$. Indeed in the tensor product it is the sum of the extended factor ideals, each with $M$th power zero. The group algebra of a subgroup embeds. Thus for large $n$ every branch gives zero after grouping by neighbourhood agreement at $Y_0$, uniformly in $Y_0$. This proves the first assertion. A nil ideal is in the Jacobson radical, which kills every simple module. Apply Theorem~\ref{between} to the annihilator, which is prime.
\end{proof}

The sublinear bound for the first Grigorchuk group at $1^\infty$ is due to Bartholdi and Erschler \cite[Proposition 4.4]{Orbit}. We now give a stronger ideal argument for this group which needs no orbit estimate.

\section{Separating the germs in a prime quotient}
\begin{theorem}\label{primegerm}
For the first Grigorchuk group every finite subset of $P_F/L_F$ generates a nilpotent two-sided ideal in $K[G]/L_F$. Thus every prime ideal is a $P_F$.
\end{theorem}
\begin{proof}
The group acts on the binary tree by the rooted interchange $a$ and
\[
                 b=(a,c),\qquad c=(a,d),\qquad d=(1,b).
\]
Put $D=\{1,b,c,d\}$, a Klein four group. At the ray $1^\infty$ sections of $D$ cycle through the same group. At any other ray the first zero makes sections eventually trivial. The stabilizer in $D$ of any such other ray has order two, since exactly two directed involutions change the bit after that zero.

Call $\xi$ singular for a term if the term fixes $\xi$ but fixes no neighbourhood pointwise. For any fixed group word the exceptional rays with sections nontrivial at arbitrarily large depths lie in a finite set of translates of $1^\infty$. Indeed apply the section formula to the word. Each generator is evaluated along the image of the ray under the corresponding suffix. It contributes trivially at large depths unless that image is $1^\infty$. In particular at a singular ray the sections eventually belong to $D$, and a nonidentity germ there has nonidentity section at every sufficiently large depth.

Fix a finite list in $P_F$. Choose $n$ large enough that for all quotients $g^{-1}h$ of terms in this list and at all their singular rays the level-$n$ sections belong to $D$. This choice is independent of any translate $Y$ of $F$. Let $E_n(Y)$ consist of the points of $Y$ alone in their level-$n$ cylinder. We claim that the coefficients of each listed sum cancel when grouped by
\begin{enumerate}
\item agreement on $Y$, and
\item agreement of germs at every point of $Y\setminus E_n(Y)$.
\end{enumerate}

Indeed, at a singular point $\xi$ of a difference of two terms agreeing on $Y$, if a second point of $Y$ shares the cylinder, the section of the difference fixes its tail. The tail of $\xi$ itself is $1^\infty$ at this depth, since otherwise its section would eventually vanish. Thus the second tail is different from $1^\infty$ and there is only one possible nonidentity section for every such difference at $\xi$. A single perturbation of $\xi$ arbitrarily deep inside its cylinder separates all the corresponding pairs. To arrange it by the group, take a small cylinder at $\xi$. The closure of its rigid orbit contains a neighbourhood of $\xi$. This neighbourhood contains a point moved by the common nontrivial germ, so the orbit meets the open set of moved points.

Make the perturbations in disjoint cylinders at the finitely many relevant singular points, deep enough to preserve every already witnessed inequality of restrictions. Their product gives $t\in G$. The partition by restrictions on $tY$ refines both tests above. The required sums therefore vanish by membership in $P_F$.

Expand any product of $k$ listed sums with arbitrary group elements inserted between them. As in the preceding theorem, act from right to left, grouping at the current translate by the two tests just proved. Each class gives a representative times an augmentation element of the pointwise fixer with germs supported only on $E_n(Y)$. On pulling these elements back to the initial translate $Y_0$, their germs are supported on the \emph{same} set $E_n(Y_0)$, because tree automorphisms preserve the level of every first separation. The inserted elements only change the translating prefixes. Germ groups have order at most four by the section calculation above, taking a common depth for any five stabilizing words. Since $|E_n(Y_0)|\le2^n$, the resulting product vanishes modulo neighbourhood agreement whenever $k>3\cdot2^n$. This proves nilpotence of the generated ideal. A prime containing $L_F$ contains every such nilpotent ideal modulo $L_F$. Apply Theorem~\ref{between}.
\end{proof}

\begin{corollary}\label{odd}
Let $G$ be a torsion generalised multi-edge spinal group of class $\mathcal C$ in \cite[Section 2.2]{KT} at an odd prime $p$. For every family on a directing ray, suppose either
\begin{enumerate}
\item the family has rank at most one, or
\item it has rank two and no column of its two-row matrix of defining vectors is zero.
\end{enumerate}
Then the conclusion of Theorem~\ref{primegerm} holds in characteristic $p$. If every family has rank at most one, then $L_F=P_F$ for every $F$.
\end{corollary}
\begin{proof}
Use standard form. The rooted cycle acts on the first digit. A generator directed at $j^\infty$ repeats on branch $j$ and has powers of the rooted cycle on the other branches. Thus every word preserves the tail of each ray after finitely many digits. The orbits of the different directing rays are disjoint. The suffix argument above shows that at a singular ray all sufficiently deep sections of a stabilizing word belong to a single directed family $D_j$, an elementary abelian group of the indicated rank. Each element of this family repeats along the directing ray. Every nonzero member moves a point arbitrarily close to that ray by linear independence of the defining vectors.

In rank one choose a point moved by a generator of the cyclic group. It separates all differences with nontrivial germ, even at a point isolated in the translate. In rank two a second tail in the cylinder leaves the directing ray on some branch. Fixing this tail forces the corresponding linear functional on $D_j$ to vanish. The nonzero column hypothesis gives a cyclic kernel, so again one perturbation separates all nontrivial differences there. The proof of Theorem~\ref{primegerm} applies, now with $1+(p^2-1)p^n$ as a sufficient product length. If only cyclic families occur, no exceptional points need to be left out of the perturbation, giving equality of the two ideals.
\end{proof}

\begin{corollary}\label{paired}
In Corollary~\ref{odd}, index the columns of a rank-two family
by the offsets $a\in\mathbb F_p^\times$ from its directing child
in the cyclic order. Write $v_a$ for the column, and $v_0=0$.
The nonzero-column hypothesis may be replaced by the following
test for each family. For each $h\ne0$ with $v_h=v_{-h}=0$,
there is some $a$ with $v_a,v_{a+h}$ linearly independent.
\end{corollary}
\begin{proof}
Fix the finite list of sums and all quotients of pairs of their
terms. Around each of their finitely many singular rays $\xi$
choose disjoint cylinders $U$ so small that every quotient
moving $\xi$ takes $U$ off itself, and the section of every
quotient fixing $\xi$ belongs to the directed family there,
with identity section for a trivial germ. This is possible by
the suffix calculation, taking the tail of $\xi$ to be the
directing ray. Choose a common level $n$ so deep that at every
such $\xi$ its level-$n$ cylinder is contained in $U$ and in
$\overline{R_U\xi}$. Every point of that cylinder has the same
rigid orbit closure since this is an orbit of a compact group.

Suppose $\xi$ and a second ray of $Y$ share the level-$n$
cylinder. At their first split let the second digit exceed the
first by $h$ in $\mathbb F_p$. A rigid move can place the first
ray in any smaller prescribed cylinder inside the level-$n$
cylinder. The second ray then follows the same prefix up to
the split and still differs by $h$ there, since all local
permutations are cyclic shifts.

If $v_h\ne0$, keep the first ray on the directing path through
the split and send it off one level later at a column independent
of $v_h$. Such a column exists by rank two. For $v_{-h}\ne0$
interchange the two rays. In the remaining case send them off
at the split at offsets $a,a+h$ given by the test. In each
case the only family element fixing both new tails is the
identity, since the two evaluations are independent. A rank-one
family needs only the single perturbation in Corollary~\ref{odd}.

Apply the moves in disjoint $U$. No previous disagreement on
$Y$ is lost. A quotient moving the centre takes the cylinder
off itself, a quotient with trivial section and fixed centre was
already the identity there, and every other quotient moves one
of the new test rays. The restrictions on the new translate
therefore refine agreement on $Y$ and germ agreement off $E_n(Y)$.
The same bound $1+(p^2-1)p^n$ for the length of a vanishing
product proves the claim.
\end{proof}

For instance at $p=5$ one may take columns $(1,0),(0,1),
(-1,-1),(0,0)$ in that order. The test is vacuous although
the fourth column vanishes.

\section{Realizing closed sets by simple modules}
Call the image on the free vector space of the rays the tree algebra. It has an augmentation character by summing coordinates. The following construction needs no growth condition on inverted orbits.

\begin{theorem}\label{dense}
If the tree algebra is nonlocal, $P_F$ is primitive for every closed $F$ with dense isolated points. Every $P_F$ is prime with semiprimitive quotient.
\end{theorem}
\begin{proof}
We use the following restriction fact twice. For a normal finite-index subgroup $N$ the restriction of a simple module is a finite direct sum of simples. It is finitely generated over $K[N]$, so take a maximal proper $K[N]$-submodule. Its finitely many translates have zero intersection by simplicity over $G$. This embeds the restriction into a finite direct sum of simple quotients.

Call a factor active on a module if it acts nontrivially. For any cylinder $U$ and $\xi\in U$ put $B=\overline{R_U\xi}$. This is clopen by the finite-index argument above. For a fixed level these sets partition the boundary into the orbits of $\overline{N_n}$, permuted transitively by $G$. In particular $H_B=\operatorname{Stab}_G(B)$ preserves $U$. The image of $K[H_B]$ on the rays of $B$ has a simple module $W_B$ on which $R_U$ acts nontrivially. To prove this take a nonprincipal simple module for the tree algebra. At a level $m$ sufficiently deep to have a cylinder $D$ inside $B$, some factor of $N_m$ is active, since $G/N_m$ is a finite $p$-group. Transitivity permits us to take $R_D$ active on a constituent. Since $N_m\le H_B$, restriction to $H_B$ has finite length. In a composition series at least one simple quotient of successive terms has $R_D$ active, because the series splits on restriction to $N_m$. Use that quotient. The augmentation ideals of the $H_B$-conjugates of $R_D$ have images spanning this module by simplicity. Any element of $K[H_B]$ acting as zero on $B$ kills each such ideal on its right in the tree algebra, since the differences have image supported in $B$. This gives the required factorization. By normality of $R_U$ in $H_B$, we may choose
\[
             a_U\in\Aug R_U,\qquad 0\ne w_B\in W_B,\qquad a_U w_B=w_B .
\]
To take $a_U$ in the subgroup algebra itself, restrict to the level product $N_n$ at the depth of $U$. All factors except $R_U$ act trivially on $B$. Some simple constituent is nonprincipal for $R_U$, and for any nonzero vector in that constituent its $\Aug R_U$-span is the whole constituent.

\paragraph{Simultaneous conditions.}
For each isolated $\xi_i$ of $F$ choose a cylinder $U_i$ meeting $F$ only there. These cylinders are pairwise disjoint. Use the preceding choices with $B_i=\overline{R_{U_i}\xi_i}$. We claim that the relations $a_{U_i}w=w$ on a common nonzero vector are consistent over $A/P_F$. It suffices to check every finite sublist, since membership of one in a left ideal uses finitely many equations.

For a nonempty finite sublist let $E$ consist of the corresponding points and $H=\bigcap_i H_{B_i}$. The orbit of the labelled tuple under $H$ is dense in $\prod_i B_i$, because $H$ contains the independent rigid groups. The module $\bigotimes_i W_{B_i}$ for $H$ factors through the action on that product. Indeed the tensor product of the operator images on the free spaces of the $B_i$ acts faithfully on the tensor product of those free spaces. This follows by separating any finite-dimensional space of operators by evaluations and coordinate functionals. The diagonal action on the product therefore has kernel contained in the kernel on the tensor module.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.78cm,>=Stealth,font=\small]
\foreach \i/\col in {0/ink,1/sea,2/copper}{
\pgfmathsetmacro{\u}{.3+4.6*\i}
\draw[rounded corners=3pt,\col,fill=\col!4] (\u,1.9) rectangle ++(3.7,1.05);
\node[\col] at (\u+1.85,2.43) {$t_{\i}B_1\times t_{\i}B_2$};
\draw[->,\col,thick] (\u+1.85,1.86)--(\u+1.85,.95);
\node at (\u+1.85,.58) {$t_{\i}\otimes(W_{B_1}\otimes W_{B_2})$};}
\draw[->,ink,bend left=23] (2.15,3.03) to node[above] {$g t_0=t_1 h$} (6.75,3.03);
\draw[->,sea,bend left=23] (6.75,3.03) to (11.35,3.03);
\end{tikzpicture}
\caption{Distinct cosets give disjoint sets of labelled pairs. An operator vanishing on the orbit must vanish separately in each matrix entry before the corresponding entry acts on the tensor module.}
\end{figure}

Induce to $G$. The induced module is killed by $P_E$, hence by $P_F$. For left coset representatives $t$, the products $\prod_i t B_i$ are disjoint for different cosets because each $B_i$ belongs to a $G$-invariant partition. On an input coset $t$, collect terms $g$ with $gt=t'h$ for each fixed output coset $t'$. An element of $P_E$ gives the zero operator in this entry on the $H$-orbit of the tuple. It also gives zero on the product by density, since noncancellation in a finite sum is open. The entry therefore vanishes on the tensor module. This verifies the claim. In the identity coset the tensor of the chosen vectors has all the required eigenvalues, as every other cylinder is fixed pointwise by $R_{U_i}$.

Pass to a maximal left ideal containing the relations in $A/P_F$. In the resulting simple module let $Y$ be the closed set from Theorem~\ref{between}. Then $P_F\subseteq\operatorname{Ann}V\subseteq P_Y$. The product tests at the end of that theorem imply $Y\preceq F$, using compactness to pass from finite levels to one translate. For each $n$ choose one isolated point in each occupied $n$-cylinder of $F$. The product of the corresponding $a_{U_i}$ fixes the common vector. The product is therefore outside $P_Y$. On some translate of $Y$ all selected cylinders must meet that translate. Indeed if one is missed its factor kills the corresponding labelled tuple and can be commuted to the right. The resulting occupied vertices are distinct. Indeed if $U_i$ lies above level $n$, all selected vertices used by that cylinder are separated from the other $U_j$, and the remaining $U_i$ lie below distinct vertices by construction. Thus $|Y_n|\ge |F_n|$ at every level. Containment up to translation now gives equality up to translation. This proves primitivity, including the empty case by augmentation.

Finally $P_F=\bigcap_{E\subset F,\ E\ {\rm finite}}P_E$ by finite separation of restrictions. This is a downward directed intersection since two finite subsets have finite union. The intersection of a downward directed family of prime ideals is prime, and an intersection of primitive ideals has semiprimitive quotient.
\end{proof}

\section{The unique just infinite quotient}
An algebra is just infinite if it is infinite-dimensional and every quotient by a nonzero ideal is finite-dimensional. The next result applies to every finitely generated branch torsion $p$-group, independently of the germ calculations and of nonlocality. Let $T$ be the kernel of the tree algebra, so $T=P_{\{\xi\}}$ for any ray by level transitivity. Write $\Delta=\Aug G$.

\begin{theorem}\label{unique}
For every two-sided ideal $I$ of $K[G]$ exactly one of the following holds.
\begin{enumerate}
\item $I\subseteq T$. The quotient by $I$ maps onto the tree algebra and is infinite-dimensional.
\item $\Delta^n\subseteq I$ for some $n\ge1$. The quotient is finite-dimensional.
\end{enumerate}
In particular the tree algebra is the unique just infinite quotient, its kernel is independent of the branch action, and $\Delta$ is the unique maximal two-sided ideal.
\end{theorem}
\begin{proof}
The tree algebra maps onto the permutation image on each level. A single vector has orbit spanning that level module, so the dimensions of these images are unbounded. The algebra $K[G]$ is generated by one and finitely many differences $s-1$, using a finite symmetric generating set. Thus $\Delta^n$ is finitely generated as a right ideal by the words of length $n$ in the differences, and has finite codimension. This proves exclusivity and the dimension assertions.

If $I$ contains no power of $\Delta$, enlarge it to an ideal $Q$ maximal with this property. A chain union still avoids each power by finite generation. The ideal $Q$ is prime, since two strictly larger ideals contain powers and so does their product. The closed set in Theorem~\ref{between} is nonempty, since $L_\varnothing=\Delta$. Hence $Q\subseteq P_F\subseteq T$ by restricting the labelled action to a point. It follows that $T$ is the largest ideal of infinite codimension. This proves both uniqueness assertions. Finally $T$ is contained in $\Delta$, and a proper ideal containing a power of $\Delta$ lies in $\Delta$ because every element of nonzero augmentation becomes a unit modulo that power.
\end{proof}

Consequently, when the tree algebra is nonlocal, every infinite-dimensional quotient has a nonprincipal simple module obtained from that one common image. By \cite[Proposition 6]{Spinal} it is faithful on the tree algebra, hence faithful on the group. The unique maximal two-sided ideal does not imply uniqueness of a maximal left ideal.

\section{The semiprime ideals}\label{end}
\begin{proof}[Proof of Theorem~\ref{classification}]
The first Grigorchuk group and the groups of Corollaries~\ref{odd} and~\ref{paired} are branch and torsion with nonlocal tree algebra \cite{B,Err,KT,Spinal}. Theorems~\ref{between} and \ref{primegerm} with Corollaries~\ref{odd} and~\ref{paired} give every prime ideal in the form $P_F$. By Theorem~\ref{dense} every such ideal is prime and is an intersection of primitive ideals from finite sets. Taking intersections proves that the prime and Jacobson radicals coincide in every quotient, with the formula asserted.

For each $f$ the sets $F$ with $f\in P_F$ form a closed invariant hereditary family by finite separation. Conversely let $\mathcal D$ be such a family. If $E$ lies outside it, then at some level $n$ no $F\in\mathcal D$ has $E_n\subseteq F_n$. Otherwise compactness and heredity give $E\in\mathcal D$. The product test with $T=E_n$ now gives an element in every $P_F$ of the family but outside $P_E$. Use the empty product if appropriate. This proves the two inverse maps, and a single orbit with all its subsets gives the asserted order rule. Mutual containment up to translation gives equal cardinalities on every level and hence equality after one translation.

For the cardinality take the ray $1^\infty$ together with $1^j0^\infty$ for $j$ in any infinite subset of the positive integers. Isolated points are dense. The numbers of occupied vertices at level $n$ are one plus the numbers of chosen $j<n$, so all these ideals differ. The compact metrizable parameter space gives the upper bound. Inclusion of the infinite index sets gives reverse inclusion of the associated primitive ideals, with strictness detected by level counts. Thus even the primitive ideals contain infinite ascending and descending chains.
\end{proof}

\begin{corollary}[Change of field]
For each group in the classification, extension and contraction
along any field extension $K\subseteq K'$ are inverse
homeomorphisms on prime spectra with the hull--kernel topology
and inverse lattice isomorphisms on semiprime ideals. For any
two-sided ideal $I$ of $A$,
\[
 \Jac\big(K'\otimes_K(A/I)\big)
       =K'\otimes_K\Jac(A/I).
\]
\end{corollary}
\begin{proof}
Every $P_F$ is defined by coefficient sums over the prime
field. Expanding each finite list of coefficients in a $K$-basis
of $K'$ shows that membership is equivalent to membership of
every coordinate. The same is true for arbitrary intersections.
The classification now identifies the two prime spectra and
all closed sets of primes containing a given semiprime ideal.
A prime over $K'$ contains the extension of $I$ precisely when
its contraction contains $I$. Intersect and pass to the quotient.
\end{proof}

\begin{question}
Is the full group algebra of the first Grigorchuk group primitive in characteristic two?
\end{question}

\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography key \texttt{Spinal}.

\end{document}